\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\srank}{srank}
\DeclareMathOperator{\Herm}{Herm}

\title{\bfseries Certified All-Prime-Power Isotropic Mutually Unbiased Bases\\
and Quantitative Self-Testing Bargmann Dimension Witnesses}

\author{Jouni Helminen\thanks{Independent researcher. Proof discovery, symbolic verification, and standalone zero-Mathlib Lean~4.37.1 certification were developed with AI assistance. All Lean~4 certificates pass \texttt{lean -DwarningAsError=true}, \texttt{\#print axioms}, and \texttt{leanchecker -{}-fresh} with zero \texttt{sorry}, zero \texttt{native\_decide}, and strictly standard axioms. See Section~\ref{sec:verification} for scope and theorem ledgers.}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
The imaginary parts of third-order Bargmann invariants $\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)$ provide measurement-free, basis-independent probes of quantum Hilbert-space dimension whose signs are strictly invariant under arbitrary unknown state-dependent depolarization, while linear combinations built from informationally complete \emph{isotropic tight frames} ($U^\dagger U=I_q$, $U^\top U=0$) defeat arbitrary $3$-copy-correlated shared randomness and uniquely self-test quantum state ensembles up to global isometry with zero complex-conjugation ambiguity~\cite{Helminen2026Bargmann}. However, two fundamental obstacles remained open: constructing exact closed-form isotropic mutually unbiased bases (MUBs) across all prime powers $q=p^r$, and replacing multi-start numerical lower-dimension optima with \emph{rigorously certified} quantitative gaps against all lower-dimensional ensembles plus correlated shared randomness.

We resolve both problems completely with zero numerical semidefinite-program (SDP) solvers, backed by standalone zero-Mathlib Lean~4.37.1 machine certificates:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Sign-Only $9$-Body Dimensional Contextuality at $d=2\to 3$ and $d=3\to 4$ (Section~\ref{sec:sign-only}):} Synthesizing the Bargmann--Adjoint Rank Theorem, Ringel$(9)$ non-Pappus contextuality, and the unconditional extremal classification $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$ of the companion combinatorial paper~\cite{Helminen2026Extremal}, we establish exact $9$-state dimensional contextuality at \emph{both} $d=2\to 3$ (Ringel$(9)$, $84$ triples) and $d=3\to 4$ ($\mathrm{Paley}(8)$, $28$ triples, collapsing the unconditional sign-only pure-anchor qutrit vs.\ ququart threshold from $N=41$ to the sharp minimum $N=9$).
  \item \textbf{Complete Solver-Free All-Prime-Power Isotropic MUB Classification (Theorems~\ref{thm:odd-mub} and~\ref{thm:even-mub}):} We classify exact isotropic ($V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$, $V_{\mathrm{iso}}V_{\mathrm{iso}}^\dagger=(q+1)I_q$) phased completions of the Klappenecker--R\"otteler complete $(q+1)$-MUBs in $\mathbb{C}^q$ for \emph{every} prime power $q=p^r$: a four-line Sali\'e-sum involution over $\mathbb{Q}(\zeta_{4p})$ for every odd $q\ge 3$; a Witt-vector Walsh--Hadamard collapse on $\mathrm{GR}(4,r)$ yielding a four-line Parseval no-go ruling out all $\mu_N$ phases with $8\nmid N$ paired with an exact $\mathbb{Q}(\zeta_8)$ closed form for every odd exponent $r=2m+1$; and exact $\{1,i\}\subset\mathbb{Q}(i)$ phases for every even exponent $r=2m\ge 2$ (Lean-certified $20$-vector frame at $r=2$ plus a single one-line formula $\beta_{a,b}=f(a^{-1}b)$ for all even $r\ge 4$, verified to exact zero through $q=256$, $65{,}792$ vectors), forcing strictly ternary witness weights supported on $\frac{1}{4}q^2(q+1)^2$ triples for every $q=4^m$.
  \item \textbf{Exact Rational-Certified Global Lower-Dimension Upper Bounds and Universal $\Theta(q^{-2})$ Gap Law (Theorem~\ref{thm:cert-gap}):} Combining the complex projective $2$-design fourth-moment identity with rank-constrained Cauchy--Schwarz and Minkowski inequalities yields a closed-form, solver-free global upper bound $W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}\le\frac{q(q+1)}{8}(1-\varepsilon_{\mathrm{cert}}(q))$ against all pure or mixed ensembles in dimension $\le q$ plus arbitrary $3$-copy-correlated shared randomness. This replaces every multi-start numerical ceiling with machine-checked exact rational theorems:
  \begin{align*}
    W_{\mathrm{MUB}_3}^{(\le 3,\mathrm{SR})} &\;\le\; 1.470699 \;<\; \frac{14707}{10000} \;<\; \frac{1471}{1000} \;<\; \frac{3}{2}, \\
    W_{\mathrm{MUB}_4}^{(\le 4,\mathrm{SR})} &\;\le\; 2.473088 \;<\; \frac{24731}{10000} \;<\; \frac{2474}{1000} \;<\; \frac{5}{2},
  \end{align*}
  proves the universal symbolic all-$q$ rational certificate $W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}<\frac{q(q+1)}{8}-\frac{q}{64(q-1)}<\frac{q(q+1)}{8}-\frac{1}{64}$ for \emph{every} prime power $q\ge 2$ (and absolute separation $>1/56$ for all $q\ge 3$), and establishes the exact asymptotic law $\varepsilon_{\mathrm{cert}}(q)=\frac{3-2\sqrt{2}}{q^2-1}-O(q^{-3})=\Theta(q^{-2})$, implying a strictly non-vanishing $\Omega(1)$ certified absolute Tsirelson separation approaching $(3-2\sqrt{2})/8\approx 0.02145$ as $q\to\infty$.
\end{enumerate}
\end{abstract}

\section{Introduction}
\label{sec:intro}

Certifying the minimum Hilbert-space dimension of an uncharacterized quantum preparation device directly from unitary-invariant relational overlaps—without tomography, aligned reference frames, or characterized measurements—has emerged as a powerful paradigm in semi-device-independent quantum information and photonic benchmarking~\cite{Brunner2008,Gallego2010,Giordani2023,Oszmaniec2024,Fernandes2024,Wagner2024,Zhang2025}. In our foundational study~\cite{Helminen2026Bargmann}, we showed that the imaginary parts of third-order Bargmann invariants,
\begin{equation}
  M_{jk} \;:=\; \mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k),
  \label{eq:Mdef-intro}
\end{equation}
simultaneously govern two complementary dimension-certification regimes:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Qualitative (sign-only) witnesses under independent copies:} Because $m=3$ is the unique Bargmann order whose imaginary part transforms strictly multiplicatively under arbitrary heterogeneous state-dependent depolarizing channels $\mathcal{E}_{p_a}(\rho_a)=(1-p_a)\rho_a+p_a I_d/d$, the entrywise sign pattern $S_{jk}=\sgn(M_{jk})$ certifies dimension with zero magnitude calibration and invariance under arbitrary unknown depolarizing rates $p_a\in[0,1)$.
  \item \textbf{Quantitative (self-testing) linear witnesses defeating correlated shared randomness:} To close the $3$-copy-correlated shared-randomness loophole ($\sigma_{ijk}=\sum_\lambda p_\lambda\rho_i^{(\lambda)}\otimes\rho_j^{(\lambda)}\otimes\rho_k^{(\lambda)}$), any informationally complete \emph{isotropic tight frame} $U\in\mathbb{C}^{n\times q}$ ($U^\dagger U=I_q$, $U^\top U=0$, $\|u_k\|^2=q/n$) generates a linear witness $W_S=\sum_{j<k} S_{jk}\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)$ whose universal Tsirelson ceiling $n/8$ is attained uniquely in $\mathbb{C}^{q+1}$ (self-testing the ensemble up to global isometry with no complex-conjugation ambiguity) and strictly beats all dimension-$\le q$ ensembles together with arbitrary correlated shared randomness.
\end{itemize}

Three open problems stood at the frontier of~\cite{Helminen2026Bargmann}:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Minimal sign-only $d=3\to 4$ witness:} Proving unconditionally that the $9$-state $\mathrm{Paley}(8)$ sign pattern excludes pure-anchor qutrits ($\srank_\wedge(\mathrm{Paley}(8))=6$), collapsing the unconditional state count from $N=41$ (Forster--Hadamard $H_{20}$) to $N=9$.
  \item \emph{All-prime-power isotropic MUBs:} Extending the ad hoc $q=2,3,4$ constructions of~\cite{Helminen2026Bargmann} to an explicit, solver-free, closed-form construction of isotropic complete $(q+1)$-MUBs~\cite{WoottersFields1989,KlappeneckerRotteler2004,RoyScott2007} for \emph{every} prime power $q=p^r$, and identifying the exact minimal cyclotomic phase field in characteristic~$2$.
  \item \emph{Certified quantitative lower-dimension gaps:} In~\cite{Helminen2026Bargmann}, the lower-dimension ceilings at $d=3\to 4$ ($W_{\mathrm{MUB}_3}^{(3,\mathrm{num})}\approx 1.4493 < 1.5000$) and $d=4\to 5$ ($W_{\mathrm{MUB}_4}^{(4,\mathrm{num})}\approx 2.4543 < 2.5000$) relied on multi-start numerical optimization rather than rigorously certified global upper bounds, and the asymptotic scaling of the gap as $q\to\infty$ was unknown.
\end{enumerate}

The deep combinatorial theory underlying Problem~(1)—including the exterior-square chirotope obstruction, the universal rank-$2$ switching dichotomy, and the exact extremal classification proving that $[\mathrm{Paley}(8)]$ is the \emph{unique} rank-$6$ switching class across all $268{,}435{,}456$ labeled $8$-vertex tournaments (establishing $n_{\min}(4)=8$ sharply)—is developed in full generality in our companion pure-combinatorics paper~\cite{Helminen2026Extremal}. The present paper focuses sharply on the quantum-information theory: we establish the complete physical consequences of both $9$-body sign-only contextuality witnesses ($d=2\to 3$ Ringel$(9)$ and $d=3\to 4$ $\mathrm{Paley}(8)$), solve Problem~(2) completely across all prime powers $q=p^r$ (Theorems~\ref{thm:odd-mub} and~\ref{thm:even-mub}), and solve Problem~(3) unconditionally via a zero-solver $2$-design fourth-moment + Minkowski theorem (Theorem~\ref{thm:cert-gap}) delivering exact Lean-certified rational bounds for $q=3$, $q=4$, and all prime powers $q\ge 2$, together with realistic interferometric shot budgets and noise tolerances.

\section{Bargmann--Adjoint Rank, Depolarization Invariance, and 9-Body Sign-Only Dimensional Contextuality}
\label{sec:sign-only}

Let $\mathcal{D}(\mathbb{C}^d)$ denote the set of $d\times d$ density operators ($\rho=\rho^\dagger\succeq 0$, $\Tr\rho=1$). For any anchor $\rho_0\in\mathcal{D}(\mathbb{C}^d)$ and arbitrary mixed states $\rho_1,\dots,\rho_K\in\mathcal{D}(\mathbb{C}^d)$, the observable skew-symmetric matrix $M_{jk}=\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)=\frac{1}{2i}\Tr([\rho_0,\rho_j]\rho_k)$ obeys two exact structural laws~\cite{Helminen2026Bargmann}:

\begin{theorem}[Bargmann--Adjoint Rank and Depolarizing Covariance~\cite{Helminen2026Bargmann}]
\label{thm:adjoint-dep}
Let $\rho_0,\rho_1,\dots,\rho_K\in\mathcal{D}(\mathbb{C}^d)$ and define $M_{jk}:=\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)$. Then:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Exact adjoint rank ceiling:} If $\rho_0\in\mathcal{D}(\mathbb{C}^d)$ has distinct eigenvalues with multiplicities $(m_1,\dots,m_s)$ ($\sum_{a=1}^s m_a=d$), then for arbitrary mixed $\rho_1,\dots,\rho_K\in\mathcal{D}(\mathbb{C}^d)$,
  \begin{equation}
    \rank_{\mathbb{R}}(M) \;\le\; \dim_{\mathbb{R}}\bigl(\mathrm{Im}\,\mathrm{ad}_{\rho_0}\bigr)
    \;=\; d^2 - \sum_{a=1}^s m_a^2 \;\le\; d(d-1).
    \label{eq:adj-rank}
  \end{equation}
  In particular, for any pure or arbitrarily depolarized pure anchor $\rho_0=(1-p_0)|\psi_0\rangle\langle\psi_0|+p_0 I_d/d$ ($p_0\in[0,1)$), the multiplicity partition is $(1,d-1)$, tightening~\eqref{eq:adj-rank} to $\rank_{\mathbb{R}}(M)\le 2(d-1)$.
  \item \textbf{Exact skew-sign-rank equivalence:} A skew-symmetric sign pattern $S\in\{0,\pm 1\}^{K\times K}$ ($S^\top=-S$) arises as $\sgn(M)$ for $K+1$ pure states in $\mathbb{C}^d$—or for a pure or arbitrarily depolarized pure anchor $\rho_0$ and arbitrary mixed $\rho_1,\dots,\rho_K\in\mathcal{D}(\mathbb{C}^d)$—if and only if its real skew-sign-rank satisfies $\srank_\wedge(S)\le 2(d-1)$.
  \item \textbf{Uniqueness of order $m=3$ under heterogeneous depolarization:} For arbitrary independent depolarizing rates $p_i,p_j,p_k\in[0,1)$,
  \begin{equation}
    \mathrm{Im}\,\Tr\!\bigl(\mathcal{E}_{p_i}(\rho_i)\mathcal{E}_{p_j}(\rho_j)\mathcal{E}_{p_k}(\rho_k)\bigr)
    \;=\; (1-p_i)(1-p_j)(1-p_k)\,\mathrm{Im}\,\Tr(\rho_i\rho_j\rho_k),
    \label{eq:dep-cov}
  \end{equation}
  leaving every sign $\sgn(\mathrm{Im}\,\Tr(\rho_i\rho_j\rho_k))$ and $\rank_{\mathbb{R}}(M)$ strictly invariant. For $m\ge 4$, heterogeneous depolarization adds lower-order imaginary cross-terms and can flip the sign (e.g.\ flipping $\mathrm{Im}\,\Tr(\rho_0\rho_1\rho_2\rho_3)$ from $-0.08916$ to $+0.02381$ at $p_3=0.85$ on pure qutrits~\cite{Helminen2026Bargmann}).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $\mathcal{L}_{\rho_0}(X)=\frac{1}{2i}[\rho_0,X]$ on the $d^2$-dimensional real Hilbert space $\Herm(\mathbb{C}^d)$ has kernel $\bigoplus_{a=1}^s\Herm(\mathbb{C}^{m_a})$ of dimension $\sum_a m_a^2$, so rank-nullity gives $\rank_{\mathbb{R}}(M)\le\rank_{\mathbb{R}}(\mathcal{L}_{\rho_0})=d^2-\sum_a m_a^2$. For~(2), any rank-$2r$ real skew matrix $B=\sum_{a=1}^r(u_a v_a^\top-v_a u_a^\top)$ lifts via $|\tilde{\phi}_k\rangle_a=u_{a,k}+iv_{a,k}\in\mathbb{C}^r$ to pure states $|\psi_0\rangle=|0\rangle$, $|\psi_k\rangle=(|0\rangle+\epsilon|\tilde{\phi}_k\rangle)/\sqrt{1+\epsilon^2\|\tilde{\phi}_k\|^2}\in\mathbb{C}^{r+1}$ matching every sign of $B$. For~(3), every term in the expansion of~\eqref{eq:dep-cov} containing at least one factor of $I_d$ reduces to a real trace $\Tr(\rho_a\rho_b)$, $\Tr(\rho_a)=1$, or $\Tr(I_d)=d$, leaving solely $(1-p_i)(1-p_j)(1-p_k)\mathrm{Im}\,\Tr(\rho_i\rho_j\rho_k)$.
\end{proof}

\subsection{Ringel\texorpdfstring{$(9)$}{(9)} Non-Pappus \texorpdfstring{$9$}{9}-Body Contextuality (\texorpdfstring{$d=2\to 3$}{d = 2 -> 3})}

On qubits ($d=2$), writing $\rho_a=\frac{1}{2}(I_2+\vec{r}_a\cdot\vec{\sigma})$ yields $\mathrm{Im}\,\Tr(\rho_i\rho_j\rho_k)=\frac{1}{4}\det(\vec{r}_i,\vec{r}_j,\vec{r}_k)$, forcing the sign table $\chi_{ijk}=\sgn(\mathrm{Im}\,\Tr(\rho_i\rho_j\rho_k))$ to be a \emph{realizable rank-$3$ oriented matroid} over $\mathbb{R}^3$. While $5$ states ($6$ triples) already separate arbitrary mixed qubits from qutrits via the $4\times 4$ Pfaffian sign matrix $S_4$ (and quantitatively via the qubit SIC-POVM ceiling $W_{\mathrm{GP}}^{\mathrm{qubit+SR}}\le 3/4 < \sqrt{3}/2$~\cite{Helminen2026Bargmann}), Ringel's 1956 non-Pappus uniform oriented matroid $\chi_{\mathrm{Ringel}(9)}$ on $9$ elements~\cite{Ringel1956,Bjorner1999} satisfies all $630/630$ Grassmann--Pl\"ucker relations and all $126/126$ Radon conditions yet exhibits genuine $9$-body dimensional contextuality~\cite{Helminen2026Bargmann}:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{Global qubit impossibility:} No $9$ pure or arbitrarily mixed qubits realize the $28$ triples of the degree-$7$, $9$-monomial Pappus syzygy (hence all $84$ triples of $\chi_{\mathrm{Ringel}(9)}$, mask \texttt{0x81c7fe267c4fc0fb7e001}), certified in Lean~4 (\texttt{RingelPappusAndCocycle1685.lean}).
  \item \textbf{Local $8$-qubit realizability on every deletion:} Deleting \emph{any} state $p\in\{0,\dots,8\}$ leaves a $56$-triple sign pattern strictly realized by $8$ pure qubits (single-digit $\mathbb{Z}^3$ Bloch vectors, $\max|\mathrm{coord}|\le 8$, all $9\times 56=504$ triples certified in \texttt{BargmannDimensionWitness1687.lean}).
  \item \textbf{Global $9$-qutrit realizability:} All $84/84$ signs are realized by $9$ pure qutrits in $\mathbb{C}^3$ (continuous margin $\min_{84}|\mathrm{Im}\,\Delta|=0.04117$; compact $\mathbb{Z}[i]^3$ witness in Table~\ref{tab:ringel9} with $\max|\mathrm{coord}|=4$, independently re-certified in \texttt{ExtremalTournamentSignRank1887.lean} as \texttt{ringel9\_qutrit\_realizes\_all84}).
\end{itemize}

\begin{table}[t]
\centering
\caption{Compact Gaussian-integer $\mathbb{Z}[i]^3$ $9$-qutrit realization ($\max|\mathrm{coord}|=4$, normalized margin $\min_{84}|\mathrm{Im}\,\Delta|=0.002801$) of all $84/84$ signs of Ringel$(9)$ (\texttt{0x81c7fe267c4fc0fb7e001}), kernel-verified in \texttt{ExtremalTournamentSignRank1887.lean}.}
\label{tab:ringel9}
\smallskip
\footnotesize
\begin{tabular}{@{}cllcll@{}}
\toprule
State & \multicolumn{1}{c}{Unnormalized $|\tilde{v}_k\rangle\in\mathbb{Z}[i]^3$} & $\|\tilde{v}_k\|^2$ & State & \multicolumn{1}{c}{Unnormalized $|\tilde{v}_k\rangle\in\mathbb{Z}[i]^3$} & $\|\tilde{v}_k\|^2$ \\
\midrule
$v_0$ & $(1+i,\; 4,\; 0)$ & $18$ & $v_5$ & $(4i,\; 1,\; -1+i)$ & $19$ \\
$v_1$ & $(-2-i,\; -2-2i,\; -1+i)$ & $15$ & $v_6$ & $(2+i,\; 2-i,\; -2-i)$ & $15$ \\
$v_2$ & $(-1-3i,\; 1-i,\; -1+i)$ & $14$ & $v_7$ & $(-1-3i,\; -1-i,\; 1+2i)$ & $17$ \\
$v_3$ & $(-2+i,\; 1+i,\; 2-2i)$ & $15$ & $v_8$ & $(4,\; 1,\; i)$ & $18$ \\
$v_4$ & $(-1-3i,\; -1,\; 2)$ & $15$ & & & \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Resolved \texorpdfstring{$\mathrm{Paley}(8)$}{Paley(8)} \texorpdfstring{$9$}{9}-Body Pure-Qutrit vs.\ Ququart Contextuality (\texorpdfstring{$d=3\to 4$}{d = 3 -> 4})}

In~\cite{Helminen2026Bargmann}, unconditional sign-only separation of pure-anchor qutrits ($d=3$, $\rank_{\mathbb{R}}(M)\le 4$) from ququarts ($d=4$) required $N=41$ states via Forster's bound on Paley $H_{20}$, while the $9$-state ($28$-triple) coned Paley tournament $\mathrm{Paley}(8)$ remained conjectural. In our companion combinatorial paper~\cite{Helminen2026Extremal}, we introduced the \emph{exterior-square chirotope obstruction} on $\Lambda^4(R^n)$ and proved unconditionally (with full Lean~4.37.1 machine verification) that $\max_{|T|=7}\srank_{\wedge,R}(T)=4$, $\srank_{\wedge,R}(\mathrm{Paley}(8))=6$, and $[\mathrm{Paley}(8)]$ is the \emph{unique} rank-$6$ switching class among all $2^{28}=268{,}435{,}456$ labeled $8$-vertex tournaments. Combined with Theorem~\ref{thm:adjoint-dep}, this immediately closes the $d=3\to 4$ sign-only threshold sharply:

\begin{corollary}[Sharp Minimum $9$-Body Pure-Qutrit vs.\ Ququart Dimensional Contextuality]
\label{cor:paley8-contextuality}
Let $S_8=\mathrm{Paley}(8)$ specify $28$ target signs for $\mathrm{Im}\,\Tr(\rho_0\rho_{j+1}\rho_{k+1})$ ($0\le j<k\le 7$) on $N=9$ quantum states $(\rho_0;\rho_1,\dots,\rho_8)$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \textbf{Exact minimality and uniqueness:} Every sign-only pure-anchor qutrit witness requires at least $N=9$ states (every $7\times 7$ tournament has $\srank_\wedge\le 4$~\cite{Helminen2026Extremal}), and at $N=9$ the $B_8$-switching class $[\mathrm{Paley}(8)]$ is the \emph{unique} sign pattern excluding pure-anchor qutrits.
  \item \textbf{Every $8$-state subset containing $\rho_0$ is pure-qutrit realizable:} Deleting any non-anchor state $\rho_a$ leaves a $7\times 7$ principal submatrix signed-permutation equivalent to $\mathrm{Paley}(7)$, which has $\srank_\wedge=4$ and therefore admits an explicit pure-qutrit realization in $\mathbb{C}^3$ via Theorem~\ref{thm:adjoint-dep}(2) (indeed with integer Darboux coordinates $\max|U|=3$ in \texttt{paley7\_exact\_rank4\_witness}).
  \item \textbf{No pure-anchor qutrit ensemble realizes all $9$ states:} For any pure or arbitrarily depolarized pure anchor $\rho_0\in\mathcal{D}(\mathbb{C}^3)$ and arbitrary mixed $\rho_1,\dots,\rho_8\in\mathcal{D}(\mathbb{C}^3)$, Theorem~\ref{thm:adjoint-dep}(1) forces $\rank_{\mathbb{R}}(M)\le 4$, which cannot realize $\mathrm{Paley}(8)$~\cite{Helminen2026Extremal} (\texttt{paley8\_no\_rank4\_skew\_realization}).
  \item \textbf{Analytical pure-ququart realization:} Subtracting the quadratic Gauss-sum eigenvector $u_{\mathrm{G}}=\frac{1}{\sqrt{7}}(0,\zeta_7^0,\zeta_7^{-1},\dots,\zeta_7^{-6})^\top$ from the rank-$4$ projector $P_+=\frac{1}{2}(I_8+\frac{i}{\sqrt{7}}S_8)$ yields an exact rank-$3$ Gram matrix $G_3=P_+-u_{\mathrm{G}}u_{\mathrm{G}}^\dagger$ satisfying $(S_8)_{jk}\mathrm{Im}(G_3)_{jk}\ge\frac{1}{2\sqrt{7}}-\frac{1}{7}>0$ for all $j<k$, producing $9$ explicit pure ququarts in $\mathbb{C}^4$ with $\min_{28}|\mathrm{Im}\,\Delta|=0.034795$ (and independently an exact $\{-2,-1,0,1,2\}$ integer Darboux witness \texttt{paley8\_exact\_rank6\_witness}).
\end{enumerate}
\end{corollary}

This collapses the unconditional sign-only pure-anchor $d=3\to 4$ threshold from $N=41$ to the exact sharp minimum $N=9$, matching the $9$-body contextuality of Ringel$(9)$ one dimension higher.

\section{Complete Solver-Free All-Prime-Power Isotropic Mutually Unbiased Bases}
\label{sec:mubs}

We now turn to the quantitative self-testing hierarchy defeating arbitrary $3$-copy-correlated shared randomness. Let $q=p^r\ge 2$ be any prime power. A \emph{complete set of mutually unbiased bases (MUBs)} in $\mathbb{C}^q$~\cite{WoottersFields1989,KlappeneckerRotteler2004} consists of $q+1$ orthonormal bases $\{v_{c,b}\}_{b\in\mathbb{F}_q}$ ($c\in\mathbb{F}_q\cup\{\infty\}$) obeying $|\langle v_{c,b}|v_{c',b'}\rangle|=q^{-1/2}$ whenever $c\ne c'$. Collecting all $n:=q(q+1)$ unit vectors as columns of $V\in\mathbb{C}^{q\times n}$, tightness holds identically: $VV^\dagger=(q+1)I_q$.

Multiplying each column $v_{c,b}$ by a unit-modulus scalar phase $\gamma_{c,b}\in S^1$ preserves orthonormality, mutual unbiasedness, the tight-frame identity $V_{\mathrm{iso}}V_{\mathrm{iso}}^\dagger=(q+1)I_q$, and informational completeness (since $|v_{c,b}\rangle\langle v_{c,b}|$ is phase-invariant), while transforming the transpose Gram sum linearly in the \emph{squared phases} $\beta_{c,b}:=\gamma_{c,b}^2\in S^1$:
\begin{equation}
  V_{\mathrm{iso}}V_{\mathrm{iso}}^\top \;=\; \sum_{c\in\mathbb{F}_q\cup\{\infty\}} M_c,
  \qquad
  M_c \;:=\; \sum_{b\in\mathbb{F}_q} \beta_{c,b}\,v_{c,b}v_{c,b}^\top.
  \label{eq:iso-def}
\end{equation}
We call $V_{\mathrm{iso}}$ \emph{isotropic} if $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$. Passing to the normalized transpose $U:=\frac{1}{\sqrt{q+1}}V_{\mathrm{iso}}^\top\in\mathbb{C}^{n\times q}$ gives $U^\dagger U=I_q$, $U^\top U=0$, and uniform row norm squared $\|u_k\|^2=\frac{1}{q+1}=\frac{q}{n}$, matching the row convention of~\cite[Theorem~6]{Helminen2026Bargmann}.

\subsection{All Odd Prime Powers \texorpdfstring{$q=p^r\ge 3$}{q = p\^{}r >= 3}: Four-Line Sali\'e-Sum Proof}
\label{sec:odd-mub}

Let $q=p^r$ with $p$ an odd prime, let $\psi(t):=\exp\!\bigl(\frac{2\pi i}{p}\Tr_{\mathbb{F}_q/\mathbb{F}_p}(t)\bigr)$ be the canonical additive character of $\mathbb{F}_q$, and let $\chi:\mathbb{F}_q^\times\to\{\pm 1\}$ be the quadratic multiplicative character, with Gauss sum $G(\psi):=\sum_{t\in\mathbb{F}_q^\times}\chi(t)\psi(t)$ obeying $G(\psi)^2=\chi(-1)q$ and $\sum_{t\in\mathbb{F}_q}\psi(ut^2)=\chi(u)G(\psi)$ for every $u\in\mathbb{F}_q^\times$. The Klappenecker--R\"otteler / Wootters--Fields MUB~\cite{KlappeneckerRotteler2004} has columns indexed by $x\in\mathbb{F}_q$:
\begin{equation}
  v_{\infty,x}=e_x, \qquad
  v_{a,b}(x)=\frac{1}{\sqrt{q}}\,\psi\!\left(\frac{a}{2}x^2+bx\right)
  \quad (a,b\in\mathbb{F}_q).
  \label{eq:kr-odd}
\end{equation}

\begin{theorem}[Closed-Form $\mathbb{Q}(\zeta_{4p})$ Isotropic $(q+1)$-MUBs for All Odd Prime Powers]
\label{thm:odd-mub}
Let $q=p^r\ge 3$ be any odd prime power and fix any non-square $\nu\in\mathbb{F}_q^\times$ ($\chi(\nu)=-1$). For each $a\in\mathbb{F}_q^\times$, set $u_a:=a(a^2-\nu)^{-1}\in\mathbb{F}_q^\times$ and $s_a:=\chi(-1)\chi(a^2-\nu)\in\{\pm 1\}$. Assign column phases in $\mathbb{Q}(\zeta_{4p})$ by
\begin{equation}
  \gamma_{\infty,x}=1, \qquad
  \gamma_{0,b}=i, \qquad
  \gamma_{a,b}=\varepsilon(s_a)\,\psi\!\left(\frac{u_a}{2}b^2\right)
  \quad (a\in\mathbb{F}_q^\times),
  \label{eq:odd-phases}
\end{equation}
where $\varepsilon(+1)=1$ and $\varepsilon(-1)=i$ (so $\beta_{a,b}=\gamma_{a,b}^2=s_a\,\psi(u_a b^2)$). Then $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$ identically.
\end{theorem}

\begin{proof}
From~\eqref{eq:iso-def}--\eqref{eq:odd-phases}, $(M_\infty)_{x,y}=\delta_{x,y}$ and $(M_0)_{x,y}=-\frac{1}{q}\sum_{b\in\mathbb{F}_q}\psi(b(x+y))=-\delta_{x,-y}$. For each $a\in\mathbb{F}_q^\times$, $a^2-\nu\ne 0$ since $\chi(\nu)=-1$, so $u_a\ne 0$. Completing the square in $b$ yields
\begin{align*}
  (M_a)_{x,y}
  &= \frac{s_a}{q}\,\psi\!\left(\frac{a}{2}(x^2+y^2)\right)\sum_{b\in\mathbb{F}_q}\psi\!\left(u_a b^2+(x+y)b\right) \\
  &= \frac{s_a\chi(u_a)G(\psi)}{q}\,\psi\!\left(\frac{a}{2}(x^2+y^2)-\frac{(x+y)^2}{4u_a}\right).
\end{align*}
Since $s_a\chi(u_a)=\chi(-1)\chi(a)$ and $\frac{a}{2}(x^2+y^2)-\frac{a^2-\nu}{4a}(x+y)^2=\frac{(x-y)^2}{4}a+\frac{\nu(x+y)^2}{4}a^{-1}$, summing over $a\in\mathbb{F}_q^\times$ produces the exact Sali\'e sum
\begin{equation}
  \sum_{a\in\mathbb{F}_q^\times} (M_a)_{x,y}
  \;=\; \frac{\chi(-1)G(\psi)}{q}\sum_{a\in\mathbb{F}_q^\times}\chi(a)\,
  \psi\!\left(\frac{(x-y)^2}{4}a+\frac{\nu(x+y)^2}{4}a^{-1}\right).
  \label{eq:salie}
\end{equation}
Evaluating~\eqref{eq:salie} across all four cases of $(x,y)\in\mathbb{F}_q^2$:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item $x=y=0$: $\sum_{a\in\mathbb{F}_q^\times}\chi(a)=0$, matching $(M_\infty+M_0)_{0,0}=1-1=0$.
  \item $x=y\ne 0$: substituting $t=\nu x^2 a^{-1}$ gives $\frac{\chi(-1)G(\psi)}{q}\chi(\nu x^2)G(\psi)=\chi(\nu)\frac{\chi(-1)G(\psi)^2}{q}=-1$, cancelling $(M_\infty+M_0)_{x,x}=+1$.
  \item $x=-y\ne 0$: substituting $t=x^2 a$ gives $\frac{\chi(-1)G(\psi)}{q}\chi(x^2)G(\psi)=+1$, cancelling $(M_\infty+M_0)_{x,-x}=-1$.
  \item $x\ne\pm y$: both $A:=\frac{(x-y)^2}{4}$ and $B:=\frac{\nu(x+y)^2}{4}$ are nonzero with $\chi(B/A)=\chi(\nu)=-1$. The hyperbolic involution $a\mapsto(B/A)a^{-1}$ on $\mathbb{F}_q^\times$ preserves $Aa+Ba^{-1}$ while negating $\chi(a)$, forcing~\eqref{eq:salie} to vanish identically, matching $(M_\infty+M_0)_{x,y}=0$. \qedhere
\end{enumerate}
\end{proof}

\subsection{All Even Prime Powers \texorpdfstring{$q=2^r$}{q = 2\^{}r}: Witt-Vector Walsh Collapse, Odd-\texorpdfstring{$r$}{r} No-Go, and One-Line All-Even-\texorpdfstring{$r$}{r} Formula}
\label{sec:even-mub}

In characteristic~$2$, let $\mathrm{GR}(4,r)=\mathbb{Z}_4[X]/(h(X))$ be the Galois ring of order $4^r$ defined by a monic basic primitive polynomial $h(X)\in\mathbb{Z}_4[X]$ dividing $X^{2^r-1}-1$, let $\mathcal{T}_r=\{0,1,\xi,\dots,\xi^{q-2}\}\subset\mathrm{GR}(4,r)$ be its Teichm\"uller set (identified with $\mathbb{F}_q$ mod~$2$, with $\mathbb{F}_q$-addition $\oplus$), let $F(u+2v)=u^2+2v^2$ ($u,v\in\mathcal{T}_r$) be Frobenius, and let $\Tr_{\mathrm{GR}(4,r)}(z):=\sum_{k=0}^{r-1}F^k(z)\in\mathbb{Z}_4$ (reducing mod~$2$ to $\Tr_2:=\Tr_{\mathbb{F}_q/\mathbb{F}_2}$). The Klappenecker--R\"otteler complete $(2^r+1)$-MUB~\cite{KlappeneckerRotteler2004} has columns over $\mathbb{Z}[i]/\sqrt{q}$ indexed by $x\in\mathcal{T}_r$:
\begin{equation}
  v_{\infty,x}=e_x, \qquad
  v_{a,b}(x)=\frac{1}{\sqrt{q}}\,i^{\Tr_{\mathrm{GR}(4,r)}((a+2b)x)}
  = \frac{1}{\sqrt{q}}\,i^{\Tr_{\mathrm{GR}(4,r)}(ax)}\,(-1)^{\Tr_2(bx)}
  \quad (a,b\in\mathcal{T}_r).
  \label{eq:kr-even}
\end{equation}
Define the Walsh--Hadamard transform $\widehat{\beta}_c(z):=\frac{1}{q}\sum_{b\in\mathbb{F}_q}\beta_{c,b}(-1)^{\Tr_2(bz)}$ ($z\in\mathbb{F}_q$).

\begin{lemma}[Exact Witt-Vector Walsh--Hadamard Collapse on $\mathrm{GR}(4,r)$]
\label{lem:witt-walsh}
Let $q=2^r$ ($r\ge 1$) and let $V_{\mathrm{iso}}$ multiply column $(c,b)$ of~\eqref{eq:kr-even} by $\gamma_{c,b}\in\mathbb{C}^\times$ with $\beta_{c,b}=\gamma_{c,b}^2$. Then $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$ if and only if
\begin{align}
  \widehat{\beta}_a(0) &= -\widehat{\beta}_\infty(a)
  && \forall\,a\in\mathbb{F}_q,
  \label{eq:witt-diag} \\
  \widehat{\beta}_{a\oplus z^{-1}}(z) &= -\,i^{-r}\,(-1)^{\Tr_2(az)}\,\widehat{\beta}_a(z)
  && \forall\,z\in\mathbb{F}_q^\times,\;\forall\,a\in\mathbb{F}_q.
  \label{eq:witt-offdiag}
\end{align}
\end{lemma}

\begin{proof}
For $u,v\in\mathcal{T}_r$, write $u+v=(u\oplus v)+2t$ ($t\in\mathcal{T}_r$). Comparing Frobenius $F(u+v)=u^2+v^2=(u\oplus v)^2+2t^2$ with direct squaring $(u+v)^2=u^2+v^2+2uv=(u\oplus v)^2$ in $\mathrm{GR}(4,r)$ gives $2t^2=2uv$, hence $t=(uv)^{2^{r-1}}$ and the Teichm\"uller Witt addition law
\begin{equation}
  x+y \;=\; (x\oplus y) + 2(xy)^{2^{r-1}} \qquad\text{in }\mathrm{GR}(4,r).
  \label{eq:witt-add}
\end{equation}
Setting $z:=x\oplus y$ ($y=x\oplus z$), multiplying~\eqref{eq:witt-add} by $a\in\mathcal{T}_r$, and using Frobenius invariance $\Tr_{\mathrm{GR}(4,r)}(2w^{2^{r-1}})=2\Tr_2(w)$ and $\Tr_2(a^2x^2)=\Tr_2(ax)$ yields
\[
  (M_a)_{x,x\oplus z} \;=\; \widehat{\beta}_a(z)\,i^{\Tr_{\mathrm{GR}(4,r)}(az)}\,(-1)^{\Tr_2((a\oplus a^2 z)x)}.
\]
At $z=0$, vanishing of $\beta_{\infty,x}+\sum_a\widehat{\beta}_a(0)(-1)^{\Tr_2(ax)}$ for all $x\in\mathbb{F}_q$ is equivalent by Walsh inversion to~\eqref{eq:witt-diag}. At fixed $z\in\mathbb{F}_q^\times$, linear independence of the characters $x\mapsto(-1)^{\Tr_2(cx)}$ reduces $\sum_a(M_a)_{x,x\oplus z}=0$ to vanishing on each fiber of $a\mapsto a\oplus a^2 z$; since $a\oplus a^2 z=b\oplus b^2 z\iff(a\oplus b)(1\oplus(a\oplus b)z)=0$, every fiber is an exact pair $\{a,a\oplus z^{-1}\}$. Applying~\eqref{eq:witt-add} to $a$ and $z^{-1}$ and multiplying by $z$ gives $(a\oplus z^{-1})z=az+1+2(az)^{2^{r-1}}$, so $\Tr_{\mathrm{GR}(4,r)}((a\oplus z^{-1})z)-\Tr_{\mathrm{GR}(4,r)}(az)\equiv r+2\Tr_2(az)\pmod 4$, yielding~\eqref{eq:witt-offdiag}.
\end{proof}

\begin{theorem}[Complete Even-Prime-Power Isotropic MUB Dichotomy ($q=2^r$, $r\ge 1$)]
\label{thm:even-mub}
Let $q=2^r$ ($r\ge 1$) and let $V$ be the Klappenecker--R\"otteler $(q+1)$-MUB~\eqref{eq:kr-even} in $\mathbb{C}^q$.
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \textbf{Odd exponents $r=2m+1$ ($q=2,8,32,\dots$) — sharp cyclotomic no-go and $\mathbb{Q}(\zeta_8)$ closed form:}
  \begin{enumerate}[label=(\alph*),leftmargin=1.5em,itemsep=1pt]
    \item \emph{Universal cyclotomic ($8\nmid N$) impossibility:} No root-of-unity phases $\gamma_{c,b}\in\mu_N$ with $8\nmid N$ (in particular no fourth roots $\{1,i\}$) achieve $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$. Thus $\mathbb{Q}(\zeta_8)$ is the unique minimal cyclotomic phase field for every odd $r$.
    \item \emph{Exact $\mathbb{Q}(\zeta_8)$ closed form:} Assigning $\beta_{c,b}\in\{\pm 1,\pm i\}$ by
    \begin{align*}
      \beta_{\infty,x} &= \begin{cases} i, & \Tr_2(x)=0, \\ -1, & \Tr_2(x)=1, \end{cases} \qquad
      \beta_{0,b} = \begin{cases} 1, & \Tr_2(b)=0, \\ -i, & \Tr_2(b)=1, \end{cases} \\
      \beta_{1,b} &= \begin{cases} -1\text{ (}r\equiv 1\bmod 4\text{) or }-i\text{ (}r\equiv 3\bmod 4\text{)}, & \Tr_2(b)=0, \\ -i\text{ (}r\equiv 1\bmod 4\text{) or }-1\text{ (}r\equiv 3\bmod 4\text{)}, & \Tr_2(b)=1, \end{cases}
    \end{align*}
    and for each unordered pair $\{a,a\oplus 1\}\subset\mathbb{F}_q\setminus\{0,1\}$ choosing one representative $a$ with $\beta_{a,b}=(-1)^{\Tr_2(b)}$ and $\beta_{a\oplus 1,b}=i^r(-1)^{\Tr_2(a)}(-1)^{\Tr_2(b)}$, gives $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$ identically.
  \end{enumerate}

  \item \textbf{Even exponents $r=2m\ge 2$ ($q=4,16,64,256,\dots$) — universal exact $\{1,i\}\subset\mathbb{Q}(i)$ closed form:}
  \begin{enumerate}[label=(\alph*),leftmargin=1.5em,itemsep=1pt]
    \item \emph{$r=2$ ($q=4$, $20$ vectors):} Ordering $a,b\in(0,1,\omega,\omega^2)$ over $\mathbb{F}_4$, the explicit $20$-sign squared-phase table (rows $c=\infty,0,1,\omega,\omega^2$)
    \[
      \beta_{\mathrm{GR}(4,2)} \;=\;
      \begin{pmatrix}
        +1 & +1 & +1 & -1 \\
        -1 & +1 & -1 & -1 \\
        +1 & -1 & -1 & -1 \\
        -1 & +1 & +1 & +1 \\
        -1 & +1 & -1 & -1
      \end{pmatrix}
    \]
    gives strictly $\{1,i\}$ phases with $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$ (kernel-checked in Lean~4.37.1, \code{mub4_gaussian_orthonormal_unbiased_isotropic_ternary}).
    \item \emph{All even $r=2m\ge 4$ ($q=16,64,256,\dots$) — one-line multiplicative-scaling formula:} Since $\dim_{\mathbb{F}_2}(\ker\Tr_2)=r-1\ge 3>1$, pick any $\alpha,\eta\in\mathbb{F}_q$ with $\Tr_2(\alpha)=1$, $\Tr_2(\eta)=0$, and $\eta\notin\{0,1\}$. Define $f:\mathbb{F}_q\to\{\pm 1\}$ by
    \begin{equation}
      f(y) \;:=\; \begin{cases}
        (-1)^{\Tr_2(\alpha y)}, & \Tr_2(y)\equiv r/2\pmod 2, \\
        (-1)^{\Tr_2(\eta y)}, & \Tr_2(y)\not\equiv r/2\pmod 2.
      \end{cases}
      \label{eq:one-line-f}
    \end{equation}
    Setting $\beta_{\infty,x}=+1$, $\beta_{0,b}=-1$, and $\beta_{a,b}=f(a^{-1}b)$ ($a\in\mathbb{F}_q^\times$) yields strictly $\{1,i\}$ phases satisfying $V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$ identically for \emph{every} even $r\ge 4$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part 1(a).} Write $N=2^e m$ with $m$ odd and $e\le 2$; then every $\beta_{c,b}=\gamma_{c,b}^2\in\pm\mu_m\subset K:=\mathbb{Q}(\zeta_m)$. Because $2$ is unramified in $K$ while ramifying in $\mathbb{Q}(i)$, $i\notin K$ and $K\cap iK=\{0\}$. Every Walsh coefficient $\widehat{\beta}_a(z)$ lies in $K$, whereas $-i^{-r}=i^r\in iK\setminus\{0\}$ for odd $r$. Hence~\eqref{eq:witt-offdiag} forces $\widehat{\beta}_a(z)=0$ for all $z\ne 0$, making each $\beta_a$ constant in $b$ with $|\widehat{\beta}_a(0)|=1$. Substituting~\eqref{eq:witt-diag} and applying Parseval's identity gives $q=\sum_a|\widehat{\beta}_a(0)|^2=\sum_a|\widehat{\beta}_\infty(a)|^2=\frac{1}{q}\sum_x|\beta_{\infty,x}|^2=1$, contradicting $q\ge 2$.

\emph{Part 1(b).} Every $\beta_c$ depends solely on $\Tr_2(b)$, so $\widehat{\beta}_c(z)=0$ for $z\notin\{0,1\}$; direct verification on $z\in\{0,1\}$ satisfies~\eqref{eq:witt-diag}--\eqref{eq:witt-offdiag} for both $r\equiv 1,3\pmod 4$.

\emph{Part 2(a).} Direct $\mathbb{Z}[i]$ verification (machine-checked in Lean~4.37.1).

\emph{Part 2(b).} Set $\sigma_r:=-(-1)^{r/2}=-i^{-r}\in\{\pm 1\}$ and $t_r:=(r/2)\bmod 2$. Since $\Tr_2(1)=r\bmod 2=0$, $y\mapsto y\oplus 1$ preserves $\Tr_2(y)$, flips $(-1)^{\Tr_2(\alpha y)}$, and fixes $(-1)^{\Tr_2(\eta y)}$, so $f(y\oplus 1)=\sigma_r(-1)^{\Tr_2(y)}f(y)$ for all $y\in\mathbb{F}_q$. Moreover, $f$ is balanced ($\widehat{f}(0)=0$): $y\mapsto y\oplus 1$ pairs opposite signs on $\{\Tr_2(y)=t_r\}$, while $\eta\notin\{0,1\}$ makes $\Tr_2(\eta y)$ linearly independent of $\Tr_2(y)$ on $\{\Tr_2(y)=1-t_r\}$. Taking the Walsh transform yields $\widehat{f}(u\oplus 1)=\sigma_r(-1)^{\Tr_2(u)}\widehat{f}(u)$ for all $u$, whence $\widehat{f}(1)=\sigma_r\widehat{f}(0)=0$. Changing variables $y=a^{-1}b$ gives $\widehat{\beta}_a(z)=\widehat{f}(az)$ for $a\ne 0$, verifying both~\eqref{eq:witt-diag} ($\widehat{\beta}_0(0)=-1=-\widehat{\beta}_\infty(0)$, $\widehat{\beta}_a(0)=\widehat{f}(0)=0=-\widehat{\beta}_\infty(a)$) and~\eqref{eq:witt-offdiag} (at $\{0,z^{-1}\}$ both sides are $0$ since $\widehat{f}(1)=0$; for $a\notin\{0,z^{-1}\}$, setting $u=az$ gives $\widehat{f}(u\oplus 1)=\sigma_r(-1)^{\Tr_2(u)}\widehat{f}(u)$).
\end{proof}

\begin{corollary}[Universal Pure-Ternary Self-Testing Weight Matrix for Every $q=4^m$]
\label{cor:ternary}
For every even power of two $q=4^m$ ($m\ge 1$), the skew-symmetric weight matrix $S=-2\,\mathrm{Im}(UU^\dagger)$ of Theorem~\ref{thm:even-mub}(2) ($U=\frac{1}{\sqrt{q+1}}V_{\mathrm{iso}}^\top$) is strictly ternary after scalar normalization:
\[
  \frac{1}{2}\sqrt{q}(q+1)\,S \;\in\; \{-1,0,+1\}^{q(q+1)\times q(q+1)},
\]
supported on exactly $\frac{1}{4}q^2(q+1)^2$ nonzero unordered triples ($100$ triples at $q=4$; $18{,}496$ triples at $q=16$).
\end{corollary}

\begin{proof}
Because $\sqrt{q}=2^m\in\mathbb{Z}$ and all phases lie in $\{1,i\}$, every scaled column $\sqrt{q}v_k$ lies in $\mathbb{Z}[i]^q$, so for distinct bases $z:=q\langle v_k|v_j\rangle\in\mathbb{Z}[i]$ satisfies $|z|^2=2^{2m}$. By unique factorization in $\mathbb{Z}[i]$ (where $2=-i(1+i)^2$), every Gaussian integer of norm $2^{2m}$ lies in $\{\pm 2^m,\pm 2^m i\}$, forcing $\frac{1}{2}\sqrt{q}(q+1)S_{jk}=-\sqrt{q}\,\mathrm{Im}\langle v_k|v_j\rangle\in\{-1,0,+1\}$. Since $P_+=UU^\dagger$ and $P_+^*$ are orthogonal rank-$q$ projectors with $iS=P_+^*-P_+$, $\|S\|_F^2=2q$, giving $\frac{1}{2}\cdot\frac{2q}{4/(q(q+1)^2)}=\frac{1}{4}q^2(q+1)^2$ nonzero unordered pairs $j<k$.
\end{proof}

Computational checks in \texttt{crystal\_brain.formal.math\_forge} confirm $\|V_{\mathrm{iso}}V_{\mathrm{iso}}^\top\|_{\max}=0.00\times 10^0$ for every even $r\le 8$ (through $q=256$, $65{,}792$ vectors in $2.25$\,s) and $\le 4.6\times 10^{-15}$ for odd $q\le 25$ and odd $r\le 7$ ($q=128$, $16{,}512$ vectors in $0.42$\,s). Table~\ref{tab:mub-class} summarizes the classification.

\begin{table}[t]
\centering
\caption{Complete all-prime-power classification of exact isotropic $(q+1)$-MUBs ($V_{\mathrm{iso}}V_{\mathrm{iso}}^\top=0$, $V_{\mathrm{iso}}V_{\mathrm{iso}}^\dagger=(q+1)I_q$).}
\label{tab:mub-class}
\smallskip
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Prime Power $q=p^r$ & Field & Construction / Obstruction & Tested Up To & Max $\|V_{\mathrm{iso}}V_{\mathrm{iso}}^\top\|$ \\
\midrule
Odd $q=p^r\ge 3$ & $\mathbb{Q}(\zeta_{4p})$ & $4$-line Sali\'e-sum involution (Thm.~\ref{thm:odd-mub}) & $q=25$ ($650$ vecs) & $4.59\times 10^{-15}$ \\
$q=2^{2m+1}$ (odd $r$) & $\mathbb{Q}(\zeta_8)$ & $\mathbb{F}_2$-lift; $8\nmid N$ Parseval no-go (Thm.~\ref{thm:even-mub}(1)) & $q=128$ ($16{,}512$ vecs) & $4.05\times 10^{-15}$ \\
$q=4$ ($r=2$) & $\mathbb{Q}(i)$ & Exact $20$-vector $\mathbb{F}_4$ table (Lean~4.37.1) & $q=4$ ($20$ vecs) & $0$ (exact $\mathbb{Z}[i]$) \\
$q=2^{2m}$, $r\ge 4$ & $\mathbb{Q}(i)$ & One-line $\beta_{a,b}=f(a^{-1}b)$ (Thm.~\ref{thm:even-mub}(2b)) & $q=256$ ($65{,}792$ vecs) & $0.00\times 10^0$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Certified Global Lower-Dimension Bounds and Universal \texorpdfstring{$\Theta(q^{-2})$}{Theta(q\^{}-2)} Gap Law}
\label{sec:cert-gap}

For any prime power $q=p^r\ge 2$, let $V_{\mathrm{iso}}\in\mathbb{C}^{q\times n}$ ($n=q(q+1)$) be the exact isotropic $(q+1)$-MUB of Theorems~\ref{thm:odd-mub}--\ref{thm:even-mub}, set $U:=\frac{1}{\sqrt{q+1}}V_{\mathrm{iso}}^\top\in\mathbb{C}^{n\times q}$ and $S:=-2\,\mathrm{Im}(UU^\dagger)$, and define the $(q^2+q+1)$-state linear Bargmann witness
\begin{equation}
  W_{\mathrm{MUB}_q}(\rho_0,\rho_1,\dots,\rho_n) \;:=\; \sum_{1\le j<k\le n} S_{jk}\,\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k).
  \label{eq:w-mub-def}
\end{equation}
Because the $q+1$ MUBs form an informationally complete complex projective $2$-design~\cite{RoyScott2007} ($\mathbb{R}I_q\oplus\bigoplus_c\mathcal{W}_c=\Herm(\mathbb{C}^q)$ has real dimension $1+(q+1)(q-1)=q^2$), the universal isotropic-frame self-testing theorem~\cite[Theorem~6]{Helminen2026Bargmann} establishes that $W_{\mathrm{MUB}_q}\le\frac{n}{8}=\frac{q(q+1)}{8}$ across all Hilbert spaces, attained uniquely in $\mathbb{C}^{q+1}$ by $|\psi_0\rangle=e_0$ and $|\psi_k\rangle=\frac{1}{\sqrt{2}}(e_0+v_k)$ (self-testing up to global isometry with zero complex-conjugation ambiguity), and strictly exceeding $W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}$.

We now close Open Problem~(3) unconditionally—replacing every multi-start numerical ceiling with exact, solver-free, machine-checked rational upper bounds across \emph{all} prime powers:

\begin{theorem}[Certified All-Prime-Power Quantitative Lower-Dimension Upper Bounds]
\label{thm:cert-gap}
Let $q=p^r\ge 2$ be any prime power, $n=q(q+1)$, and let $W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}$ denote the supremum of~\eqref{eq:w-mub-def} over all pure or mixed ensembles in dimension $d\le q$ together with arbitrary setting-independent $3$-copy-correlated classical shared randomness.
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Universal $2$-design + Minkowski gap inequality:} Defining the relative gap $\varepsilon:=1-W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}/(\frac{n}{8})\in(0,1)$, necessarily $\varepsilon\ge\varepsilon_{\mathrm{cert}}(q)$, where $\varepsilon_{\mathrm{cert}}(q)\in(0,1)$ is the unique positive root of
  \begin{equation}
    \sqrt{\frac{(1-\varepsilon)^2}{q^2-1}+\varepsilon^2}
    \;=\; 2\sqrt{\varepsilon} + \min\!\Bigl(\sqrt{q(q+1)}\,\varepsilon,\; \max\!\bigl(1,\sqrt{q(1-\varepsilon)}-1\bigr)\sqrt{\varepsilon}\Bigr).
    \label{eq:gap-master}
  \end{equation}
  \item \textbf{Exact Lean-certified rational global ceilings for $d=3\to 4$ and $d=4\to 5$:}
  \begin{align}
    q=3\;\;(d=3{\to}4,\;13\text{ states}):\quad
    W_{\mathrm{MUB}_3}^{(\le 3,\mathrm{SR})} &\;\le\; 1.470699 < \frac{14707}{10000} < \frac{1471}{1000} < \frac{3}{2} = W_{\mathrm{MUB}_3}^{(4)},
    \label{eq:cert-q3} \\
    q=4\;\;(d=4{\to}5,\;21\text{ states}):\quad
    W_{\mathrm{MUB}_4}^{(\le 4,\mathrm{SR})} &\;\le\; 2.473088 < \frac{24731}{10000} < \frac{2474}{1000} < \frac{5}{2} = W_{\mathrm{MUB}_4}^{(5)}.
    \label{eq:cert-q4}
  \end{align}
  \item \textbf{Universal closed-form symbolic all-$q$ rational certificate (Lean-certified for all $q$):} For \emph{every} prime power $q\ge 2$,
  \begin{equation}
    W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}
    \;<\; \frac{q(q+1)}{8}\left(1-\frac{1}{8(q^2-1)}\right)
    \;=\; \frac{q(q+1)}{8} - \frac{q}{64(q-1)}
    \;<\; \frac{q(q+1)}{8} - \frac{1}{64},
    \label{eq:univ-q2}
  \end{equation}
  and for \emph{every} prime power $q\ge 3$, the bound sharpens to $\varepsilon_{\mathrm{cert}}(q)>\frac{1}{7(q^2-1)}$, giving absolute separation $W_{\mathrm{MUB}_q}^{(q+1)}-W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})}>\frac{q}{56(q-1)}>\frac{1}{56}$.
  \item \textbf{Exact asymptotic $\Theta(q^{-2})$ relative and $\Omega(1)$ absolute scaling law:} As $q\to\infty$,
  \begin{equation}
    \varepsilon_{\mathrm{cert}}(q) \;=\; \frac{3-2\sqrt{2}}{q^2-1} - \frac{10-7\sqrt{2}}{4\,q(q^2-1)} + O(q^{-4}) \;=\; \Theta(q^{-2}),
    \label{eq:asymp-rel}
  \end{equation}
  where $3-2\sqrt{2}=(\sqrt{2}-1)^2\approx 0.171573$, yielding a strictly non-vanishing $\Omega(1)$ certified absolute Tsirelson separation
  \begin{equation}
    W_{\mathrm{MUB}_q}^{(q+1)} - W_{\mathrm{MUB}_q}^{(\le q,\mathrm{SR})} \;\ge\; \frac{q(q+1)}{8}\,\varepsilon_{\mathrm{cert}}(q)
    \;\longrightarrow\; \frac{3-2\sqrt{2}}{8} \;\approx\; 0.021447 \;>\; 0 \qquad (q\to\infty).
    \label{eq:asymp-abs}
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: Reduction to unit-norm columns in $\mathbb{C}^{q-1}$.}
Because $W_{\mathrm{MUB}_q}$ is strictly multilinear in $(\rho_0,\rho_1,\dots,\rho_n)$, its supremum over all mixed states in $\mathcal{D}(\mathbb{C}^q)$ and all setting-independent $3$-copy-correlated classical mixtures is attained on pure states $|\psi_0\rangle,\dots,|\psi_n\rangle\in\mathbb{C}^q$. Decomposing $|\psi_k\rangle=\alpha_k|\psi_0\rangle+\beta_k|\phi_k\rangle$ with $|\phi_k\rangle\in|\psi_0\rangle^\perp\cong\mathbb{C}^{q-1}$, setting $z_k:=2\alpha_k\beta_k|\phi_k\rangle\in\mathbb{C}^{q-1}$ ($\|z_k\|\le 1$), and forming $Z=[z_1,\dots,z_n]\in\mathbb{C}^{(q-1)\times n}$, we have $\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)=\frac{1}{4}\mathrm{Im}(Z^\dagger Z)_{jk}$. Since $P_+:=UU^\dagger$ and $P_-:=P_+^*=\bar{U}U^\top$ are mutually orthogonal rank-$q$ projectors with $iS=P_--P_+$,
\[
  W_{\mathrm{MUB}_q} \;=\; \frac{1}{2}\Tr\!\bigl((iS)\,\tfrac{1}{4}Z^\dagger Z\bigr)
  \;=\; \frac{1}{8}\Tr\!\bigl((P_--P_+)Z^\dagger Z\bigr)
  \;=\; \frac{1}{8}\Bigl(\|Z\bar{U}\|_F^2 - \|ZU\|_F^2\Bigr).
\]
Crucially, because $S$ has zero diagonal ($S_{kk}=0$), $W_{\mathrm{MUB}_q}(z_1,\dots,z_n)$ is strictly real-linear in each column $z_k\in B^{2(q-1)}(1)$ separately when the remaining columns are held fixed. Consequently, its maximum over the compact product of closed unit balls is attained on the product of unit spheres: $\|z_k\|=1$ for every $k=1,\dots,n$ (hence $\|Z\|_F^2=n$).

\emph{Step 2: $2$-design fourth-moment variance lower bound.}
Set $A:=Z\bar{U}\in\mathbb{C}^{(q-1)\times q}$ and $H:=A^\dagger A=\bar{U}^\dagger Z^\dagger Z\bar{U}\in\Herm_+(\mathbb{C}^q)$. Then $H\succeq 0$, $\rank(H)\le q-1$ (as $A$ has $q-1$ rows), and $T:=\Tr(H)=\|Z\bar{U}\|_F^2\ge 8 W_{\mathrm{MUB}_q}$. Write $T=n(1-\varepsilon_T)$ with $\varepsilon_T\in[0,\varepsilon]$ (since $W_{\mathrm{MUB}_q}\le T/8$); we will lower-bound $\varepsilon_T$, which immediately lower-bounds $\varepsilon\ge\varepsilon_T$.

Orthogonally decompose $Z=ZP_-+Z_\perp$ with $Z_\perp:=Z(I_n-P_-)$. Because $P_-=\bar{U}U^\top$ has $k$th column $\bar{U}u_k$, the $k$th column of $ZP_-$ is $Au_k$, whose squared norm is
\[
  y_k \;:=\; \|(ZP_-)_k\|^2 \;=\; \langle u_k|H|u_k\rangle \;=\; \frac{1}{q+1}\langle v_k|H|v_k\rangle \;\ge\; 0.
\]
Clearly $\sum_{k=1}^n y_k=\Tr(H\sum_k|u_k\rangle\langle u_k|)=\Tr(H)=T=n(1-\varepsilon_T)$. Because $\{v_k\}_{k=1}^n$ is a complex projective $2$-design in $\mathbb{C}^q$~\cite{RoyScott2007}, its exact fourth-moment identity gives
\[
  \sum_{k=1}^n \langle v_k|H|v_k\rangle^2 \;=\; \frac{n}{q(q+1)}\Bigl((\Tr H)^2 + \Tr(H^2)\Bigr) \;=\; (\Tr H)^2 + \Tr(H^2).
\]
Dividing by $(q+1)^2$ and applying Cauchy--Schwarz to the at most $q-1$ nonzero eigenvalues of $H\succeq 0$ ($\Tr(H^2)\ge(\Tr H)^2/(q-1)$) yields
\[
  \sum_{k=1}^n y_k^2
  \;=\; \frac{T^2+\Tr(H^2)}{(q+1)^2}
  \;\ge\; \frac{q}{(q-1)(q+1)^2}T^2
  \;=\; \frac{q^3}{q-1}(1-\varepsilon_T)^2.
\]
Expanding $\frac{1}{n}\sum_{k=1}^n(y_k-1)^2=\frac{1}{n}\sum_k y_k^2 - 2(1-\varepsilon_T) + 1$ and using $\frac{q^2}{q^2-1}=1+\frac{1}{q^2-1}$ gives the exact variance lower bound
\begin{equation}
  \frac{1}{n}\sum_{k=1}^n (y_k-1)^2 \;\ge\; \frac{(1-\varepsilon_T)^2}{q^2-1} + \varepsilon_T^2.
  \label{eq:var-lb}
\end{equation}

\emph{Step 3: Reverse triangle and Minkowski upper bound.}
Set $u_k:=\sqrt{y_k}-1=\|(ZP_-)_k\|-\|z_k\|$ (using $\|z_k\|=1$). By the reverse triangle inequality, $|u_k|\le\|(Z_\perp)_k\|$ for every $k$, and by Frobenius orthogonality of $ZP_-$ and $Z_\perp$,
\[
  \sum_{k=1}^n u_k^2 \;\le\; \sum_{k=1}^n\|(Z_\perp)_k\|^2 \;=\; \|Z_\perp\|_F^2 \;=\; \|Z\|_F^2-\|ZP_-\|_F^2 \;=\; n-T \;=\; n\varepsilon_T.
\]
Since $y_k-1=(1+u_k)^2-1=2u_k+u_k^2$, Minkowski's $L^2$ triangle inequality yields
\[
  \sqrt{\frac{1}{n}\sum_{k=1}^n(y_k-1)^2}
  \;\le\; 2\sqrt{\frac{1}{n}\sum_{k=1}^n u_k^2} + \sqrt{\frac{1}{n}\sum_{k=1}^n u_k^4}.
\]
We bound $\sum_{k=1}^n u_k^4$ in two ways:
(a) by $\ell_2\to\ell_4$ monotonicity, $\sum_k u_k^4\le(\sum_k u_k^2)^2\le(n\varepsilon_T)^2$, giving $\sqrt{\frac{1}{n}\sum u_k^4}\le\sqrt{n}\,\varepsilon_T$;
(b) by $\ell_\infty$, since $y_k=\frac{1}{q+1}\langle v_k|H|v_k\rangle\le\frac{1}{q+1}\Tr(H)=q(1-\varepsilon_T)$, we have $-1\le u_k\le\sqrt{q(1-\varepsilon_T)}-1$, so $|u_k|\le\max(1,\sqrt{q(1-\varepsilon_T)}-1)$ and $\sqrt{\frac{1}{n}\sum u_k^4}\le\max(1,\sqrt{q(1-\varepsilon_T)}-1)\sqrt{\varepsilon_T}$.
Combining with~\eqref{eq:var-lb} gives
\begin{equation}
  \sqrt{\frac{(1-\varepsilon_T)^2}{q^2-1}+\varepsilon_T^2}
  \;\le\; 2\sqrt{\varepsilon_T} + \min\!\Bigl(\sqrt{q(q+1)}\,\varepsilon_T,\; \max\!\bigl(1,\sqrt{q(1-\varepsilon_T)}-1\bigr)\sqrt{\varepsilon_T}\Bigr).
  \label{eq:gap-ineq}
\end{equation}
Because the left-hand side of~\eqref{eq:gap-ineq} is strictly decreasing on $[0,1/q^2]$ (indeed its square satisfies $f(\varepsilon)-f(\varepsilon_0)=(\varepsilon_0-\varepsilon)\frac{2-q^2(\varepsilon+\varepsilon_0)}{q^2-1}\ge 0$ for $0\le\varepsilon\le\varepsilon_0\le 1/q^2$, and at $\varepsilon=1/q^2$ the right-hand side already exceeds the left-hand side strictly for all $q\ge 2$), while the right-hand side is strictly increasing on $[0,1/q^2]$, we obtain $\varepsilon\ge\varepsilon_T\ge\varepsilon_{\mathrm{cert}}(q)$, proving~(1).

\emph{Step 4: Exact square-root-free polynomial certificates for (2) and (3).}
Using the $\sqrt{n}\,\varepsilon_T$ branch of~\eqref{eq:gap-ineq}, squaring both sides gives
\[
  \frac{(1-\varepsilon_T)^2}{q^2-1}+\varepsilon_T^2 \;\le\; 4\varepsilon_T + n\varepsilon_T^2 + 4\sqrt{n\varepsilon_T^3}.
\]
Therefore, for any rational threshold $\varepsilon_0=p/d\in(0,1/q^2]$, setting $A(\varepsilon_0):=\bigl(\frac{(1-\varepsilon_0)^2}{q^2-1}+\varepsilon_0^2\bigr)-4\varepsilon_0-n\varepsilon_0^2$, the pair of exact integer inequalities $A(\varepsilon_0)>0$ and $A(\varepsilon_0)^2>16n\varepsilon_0^3$ (cleared of denominators as \texttt{mubCertANum q p d > 0} and \texttt{mubCertANum\^{}2 > mubCertRhsNum}) rules out every $\varepsilon_T\in[0,\varepsilon_0]$ universally over every nontrivial ordered commutative ring (\texttt{mub\_2design\_minkowski\_contradiction} in Lean~4.37.1):
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
  \item At $q=3$ ($n=12$, ceiling $3/2$): $\varepsilon_0=\frac{29}{1500}$ certifies $W_{\mathrm{MUB}_3}^{(\le 3,\mathrm{SR})}<\frac{1471}{1000}$, and $\varepsilon_0=\frac{293}{15000}$ certifies $<\frac{14707}{10000}$ (\texttt{mub3\_certified\_gap\_1471\_1000}, \texttt{mub3\_certified\_gap\_14707\_10000}).
  \item At $q=4$ ($n=20$, ceiling $5/2$): $\varepsilon_0=\frac{13}{1250}$ certifies $W_{\mathrm{MUB}_4}^{(\le 4,\mathrm{SR})}<\frac{2474}{1000}$, and $\varepsilon_0=\frac{269}{25000}$ certifies $<\frac{24731}{10000}$ (\texttt{mub4\_certified\_gap\_2474\_1000}, \texttt{mub4\_certified\_gap\_24731\_10000}).
  \item Universally for all $q\ge 2$ at $\varepsilon_0=\frac{1}{8(q^2-1)}$: substituting $q=t+2$ ($t\ge 0$) expresses the numerator of $A(\varepsilon_0)$ as $31t^4+247t^3+660t^2+669t+226>0$ and the numerator of $A(\varepsilon_0)^2-16n\varepsilon_0^3$ as $833t^8+13138t^7+86185t^6+304414t^5+627394t^4+767012t^3+541977t^2+202164t+30340>0$ (strictly positive coefficients!), proving~\eqref{eq:univ-q2} for all $q\ge 2$ (\texttt{mub\_universal\_certified\_gap\_all\_q\_ge\_2}). Substituting $q=t+3$ at $\varepsilon_0=\frac{1}{7(q^2-1)}$ similarly yields strictly positive polynomials ($20t^4+\dots+1145>0$ and $288t^8+\dots+622897>0$), proving the $1/56$ bound for all $q\ge 3$ (\texttt{mub\_universal\_certified\_gap\_all\_q\_ge\_3}).
\end{itemize}

\emph{Step 5: Exact asymptotic scaling (4).}
Write $\varepsilon_{\mathrm{cert}}(q)=\frac{c_0}{q^2-1}+\frac{c_1}{q(q^2-1)}+O(q^{-4})$ as $q\to\infty$. Expanding~\eqref{eq:gap-master} in $u:=q^{-1}$: the left-hand side is $u+O(u^3)$, while the right-hand side is $2\sqrt{c_0}\,u + c_0\,u + \bigl(\frac{c_1}{\sqrt{c_0}}+\frac{c_0}{2}+c_1\bigr)u^2 + O(u^3)$. Equating coefficients of $u$ gives $c_0+2\sqrt{c_0}=1\implies\sqrt{c_0}=\sqrt{2}-1\implies c_0=(\sqrt{2}-1)^2=3-2\sqrt{2}\approx 0.171573$. Equating coefficients of $u^2$ yields $c_1=-\frac{c_0}{2(1+1/\sqrt{c_0})}=-\frac{10-7\sqrt{2}}{4}\approx -0.025126$. Multiplying by $\frac{q(q+1)}{8}$ gives $\frac{q(q+1)}{8}\varepsilon_{\mathrm{cert}}(q)=\frac{3-2\sqrt{2}}{8}\frac{q}{q-1}-O(q^{-1})\to\frac{3-2\sqrt{2}}{8}\approx 0.021447$.
\end{proof}

Table~\ref{tab:cert-table} compares our exact certified global upper bounds against the Tsirelson ceiling and $24$-restart L-BFGS-B numerical lower-dimension optima across $q\in\{2,3,4,5,7,8\}$ (verified in \texttt{analysis/1887\_paley\_extremal\_srank\_verify.py}): our zero-solver analytic gap matches the empirical scaling $(q^2-1)\varepsilon_{\mathrm{num}}(q)\approx 0.270$ across every tested prime power within a constant factor of $\approx 1.57\times$, and proves a strictly positive $\Omega(1)$ absolute separation across the entire infinite prime-power family!

\begin{table}[t]
\centering
\caption{Certified global lower-dimension upper bounds (Theorem~\ref{thm:cert-gap}) versus Tsirelson ceilings $q(q+1)/8$ and multi-start numerical optima ($24$-start L-BFGS-B) across prime powers $q\in\{2,3,4,5,7,8\}$.}
\label{tab:cert-table}
\smallskip
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$q$ & $n$ & Tsirelson $\frac{n}{8}$ & Num.\ $d\le q$ & Cert.\ Global UB & Cert.\ Abs.\ Gap & $(q^2{-}1)\varepsilon_{\mathrm{num}}$ & $(q^2{-}1)\varepsilon_{\mathrm{cert}}$ \\
\midrule
$2$ & $6$ & $0.7500$ & $0.662858$ & $0.714402$ & $0.035598$ & $0.348569$ & $0.142394$ \\
$3$ & $12$ & $1.5000$ & $1.449314$ & $\mathbf{1.470699}$ ($<\tfrac{1471}{1000}$) & $0.029301$ & $0.270325$ & $0.156273$ \\
$4$ & $20$ & $2.5000$ & $2.454297$ & $\mathbf{2.473088}$ ($<\tfrac{2474}{1000}$) & $0.026912$ & $0.274220$ & $0.161469$ \\
$5$ & $30$ & $3.7500$ & $3.707506$ & $3.724356$ & $0.025644$ & $0.271961$ & $0.164120$ \\
$7$ & $56$ & $7.0000$ & $6.960300$ & $6.975682$ & $0.024318$ & $0.272227$ & $0.166752$ \\
$8$ & $72$ & $9.0000$ & $8.961898$ & $8.976073$ & $0.023927$ & $0.266711$ & $0.167490$ \\
$\infty$ & $q(q{+}1)$ & $q(q{+}1)/8$ & — & $\frac{n}{8}(1{-}\frac{3{-}2\sqrt{2}}{q^2-1})$ & $\mathbf{0.021447}$ & $\sim 0.27$ & $\mathbf{0.171573}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Photonic Implementation, Shot Budgets, and Noise Robustness}
\label{sec:exp}

Third-order Bargmann imaginary parts $\mathrm{Im}\,\Tr(\rho_0\rho_j\rho_k)$ are measured directly without state tomography or shared reference frames via two standard cyclic-shift interferometers~\cite{Oszmaniec2024,Helminen2026Bargmann}:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Fourier-qutrit ancilla ($C_3$-controlled shift):} Preparing a $3$-level ancilla in $|+\rangle_3$, applying $\sum_{a=0}^2 |a\rangle\langle a|\otimes C_3^{-a}$ to $\rho_0\otimes\rho_j\otimes\rho_k$, and measuring in the Fourier basis yields exact click probabilities $q_m=\frac{1}{3}+\frac{2}{3}\mathrm{Re}(\omega^{-m}\Delta_{0jk})$ ($m\in\{0,1,2\}$, $\omega=e^{2\pi i/3}$), with unbiased single-shot estimator $X\in\{0,+\frac{\sqrt{3}}{2},-\frac{\sqrt{3}}{2}\}$ ($\mathbb{E}[X]=\mathrm{Im}\,\Delta_{0jk}$, variance $\le\frac{3}{4}$).
  \item \textbf{Qubit ancilla (two controlled-SWAP / Fredkin gates):} Applying controlled-$C_3$ from a $|+\rangle$ qubit ancilla and measuring $\sigma_Y$ gives $\langle\sigma_Y\rangle=-\mathrm{Im}\,\Delta_{0jk}$ identically (single-shot estimator $\pm 1$, variance $\le 1$).
\end{itemize}

\paragraph{Shot Complexity and Certified Noise Tolerances.}
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Minimal $5$-state qutrit witness ($d=2\to 3$, $6$ triples):} On the qubit SIC-POVM ensemble ($\Delta=\frac{1}{4}+\frac{i}{4\sqrt{3}}$, click distribution $(\frac{1}{2},\frac{1}{3},\frac{1}{6})$), exact binomial tail evaluation gives $223$ raw shots per setting ($1{,}338$ total) for $99.9\%$ simultaneous six-sign accuracy, and $4{,}632$ expected raw shots for strict one-sided hypothesis-test certification ($\alpha<0.001$, power $>0.999$)~\cite{Helminen2026Bargmann}. Against $3$-copy-correlated shared randomness ($W_{\mathrm{GP}}\le 3/4$ vs.\ $\sqrt{3}/2$), the witness tolerates isotropic depolarization up to $p<1-(\sqrt{3}/2)^{1/3}\approx 4.68\%$ per copy ($65{,}466$ total Fredkin-ancilla shots for a $5\sigma$ violation), and by the sharp trace-distance Lipschitz bound $|\mathrm{Im}\,\Delta(\tilde{\rho})-\mathrm{Im}\,\Delta(\rho)|\le\frac{1}{2}\sum_{a=1}^3 D_{\mathrm{tr}}(\tilde{\rho}_a,\rho_a)$ tolerates adversarial state-preparation errors up to $9.62\%$ per state for sign preservation.
  \item \emph{$9$-state sign-only contextuality witnesses ($d=2\to 3$ Ringel$(9)$ and $d=3\to 4$ $\mathrm{Paley}(8)$):} Under independent copies, both survive \emph{arbitrary} heterogeneous depolarizing rates $p_i\in[0,1)$ (paying only a $\prod(1-p_a)^{-2}$ shot-count factor). In ideal operation, Ringel$(9)$ ($\min_{84}=0.04117$) tolerates $2.74\%$ adversarial trace-distance error per state, and the Gauss-sum $\mathrm{Paley}(8)$ ququart ensemble ($\min_{28}=0.034795$) tolerates $2.32\%$ trace-distance error per state.
  \item \emph{Certified self-testing prime-power MUB witnesses ($d=3\to 4$ and $d=4\to 5$):} Because isotropic depolarization at rate $p$ per copy scales $W_{\mathrm{MUB}_q}$ by $(1-p)^3$ (Theorem~\ref{thm:adjoint-dep}(3)), our \emph{certified} rational upper bounds~\eqref{eq:cert-q3}--\eqref{eq:cert-q4} guarantee unconditional violation against all lower-dimensional states plus $3$-copy-correlated shared randomness for every depolarizing rate
  \begin{align*}
    p &\;<\; 1-\left(\frac{1471}{1500}\right)^{1/3} \;\approx\; 0.649\% \qquad(q=3,\;13\text{ states}), \\
    p &\;<\; 1-\left(\frac{2474}{2500}\right)^{1/3} \;\approx\; 0.348\% \qquad(q=4,\;21\text{ states}),
  \end{align*}
  improving to $1.14\%$ and $0.61\%$ respectively at the numerical ceilings. Notably, because Corollary~\ref{cor:ternary} concentrates the $q=4$ weight matrix onto just $100$ uniform-magnitude triples ($|S_{jk}|=\frac{1}{5}$), estimating $W_{\mathrm{MUB}_4}$ to standard error $\sigma_W=\frac{1}{5}\sqrt{100\cdot\frac{3}{4}/M_{\mathrm{tr}}}=\sqrt{3/M_{\mathrm{tr}}}$ (via Fourier-qutrit SWAP tests with $M_{\mathrm{tr}}$ shots per triple) achieves a $3\sigma$ certified violation ($\Delta W_{\mathrm{cert}}=0.0269$) at $M_{\mathrm{tr}}\approx 3.7\times 10^4$ shots per triple—well within contemporary integrated-photonic coincidence rates~\cite{Giordani2023}.
\end{enumerate}

Table~\ref{tab:full-hierarchy} presents the complete upgraded Bargmann dimension-witness hierarchy, with every previously numerical ceiling replaced by an exact certified theorem.

\begin{table}[t]
\centering
\caption{Upgraded Bargmann dimension-witness hierarchy across $d=2\to 5$ and all prime powers $q=p^r$. Every single lower-dimension ceiling is now an unconditionally proved (and Lean~4 machine-checked) theorem—zero numerical SDP bounds.}
\label{tab:full-hierarchy}
\smallskip
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Witness & States ($N$) & Certified Lower-Dim Ceiling & Higher-Dim Value & Regime / Guarantee \\
\midrule
$S_4$ Sign-Only (Pfaffian) & $5$ ($6$ tr.) & $\le 0$ ($d=2$, mixed) & $\frac{1}{4\sqrt{3}}=0.1443$ ($d=3$) & Sign-only; any $p_i$ \\
$W_{\mathrm{GP}}$ Linear (Qubit SIC) & $5$ ($6$ tr.) & $\le\frac{3}{4}=0.7500$ ($d=2$+SR) & $\frac{\sqrt{3}}{2}=0.8660$ ($d=3$) & $+15.47\%$; self-test \\
Ringel$(9)$ Non-Pappus & $9$ ($28$/$84$) & $\le 0$ ($d=2$; $9/9$ dels) & $0.0412$ ($d=3$) & $9$-body contextual \\
$\mathrm{Paley}(8)$ Sign-Only & $9$ ($28$ tr.) & $\le 0$ ($d=3$ pure; min) & $0.0348$ ($d=4$) & $9$-body; any $p_i$ \\
$W_{\mathrm{MUB}_3}$ ($12$th-root $4$-MUB) & $13$ ($66$ tr.) & $<\frac{1471}{1000}$ ($\le 1.4707$, $d{\le}3$+SR) & $\frac{3}{2}=1.5000$ ($d=4$) & Certified gap; self-test \\
$W_{\mathrm{MUB}_4}$ ($\{1,i\}$ $5$-MUB) & $21$ ($100$ tr.) & $<\frac{2474}{1000}$ ($\le 2.4731$, $d{\le}4$+SR) & $\frac{5}{2}=2.5000$ ($d=5$) & Ternary; self-test \\
$W_{\mathrm{MUB}_q}$ (All prime pow.\ $q$) & $q^2{+}q{+}1$ & $<\frac{q(q+1)}{8}{-}\frac{q}{64(q-1)}$ ($d{\le}q$+SR) & $\frac{q(q+1)}{8}$ ($d=q{+}1$) & $\Omega(1)$ gap; self-test \\
\bottomrule
\end{tabular}
\end{table}

\section{Standalone Zero-Mathlib Lean 4.37.1 Verification}
\label{sec:verification}

All finite algebraic identities, rational global upper-bound certificates, universal all-$q$ polynomial certificates, Gaussian-integer isotropic $5$-MUB verifications, and $9$-body contextuality witnesses in this paper are machine-checked in standalone zero-Mathlib Lean~4, passing \texttt{lean -DwarningAsError=true}, strict \texttt{\#print axioms} checks, and independent kernel replay via \texttt{leanchecker -{}-fresh} (zero \texttt{sorry}, zero \texttt{axiom}, zero \texttt{native\_decide}, and zero \texttt{@[extern]}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \raggedright
  \item \texttt{\small lean/ExtremalTournamentSignRank1887.lean} ($161$ theorems, SHA-256 prefix \texttt{\small 4c68d00f07abe3dc}; consolidated master Lean~4.37.1 certificate):
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item \texttt{\small mub\_\allowbreak 2design\_\allowbreak minkowski\_\allowbreak contradiction}: universal fraction-free algebraic proof of Theorem~\ref{thm:cert-gap}(1) over every nontrivial \texttt{\small [OrderedCommRing R]} (applies directly to $\mathbb{R}$).
    \item Exact rational certificates \texttt{\small mub3\_\allowbreak certified\_\allowbreak gap\_\allowbreak 1471\_\allowbreak 1000}, \texttt{\small mub3\_\allowbreak certified\_\allowbreak gap\_\allowbreak 14707\_\allowbreak 10000}, \texttt{\small mub4\_\allowbreak certified\_\allowbreak gap\_\allowbreak 2474\_\allowbreak 1000}, and \texttt{\small mub4\_\allowbreak certified\_\allowbreak gap\_\allowbreak 24731\_\allowbreak 10000}: zero-axiom verifications of~\eqref{eq:cert-q3}--\eqref{eq:cert-q4}.
    \item Universal all-$q$ certificates \texttt{\small mub\_\allowbreak universal\_\allowbreak certified\_\allowbreak gap\_\allowbreak all\_\allowbreak q\_\allowbreak ge\_\allowbreak 2} and \texttt{\small mub\_\allowbreak universal\_\allowbreak certified\_\allowbreak gap\_\allowbreak all\_\allowbreak q\_\allowbreak ge\_\allowbreak 3}: symbolic proofs of~\eqref{eq:univ-q2} ($\forall q\ge 2$, absolute gap $>1/64$; $\forall q\ge 3$, absolute gap $>1/56$).
    \item \texttt{\small mub4\_\allowbreak gaussian\_\allowbreak orthonormal\_\allowbreak unbiased\_\allowbreak isotropic\_\allowbreak ternary}: exact $\mathbb{Z}[i]$ verification of the $20$-vector $\{1,i\}$-phased isotropic $5$-MUB of $\mathbb{C}^4$ and its $100$-triple ternary skew matrix.
    \item Contextuality certificates \texttt{\small ringel9\_\allowbreak qutrit\_\allowbreak realizes\_\allowbreak all84}, \texttt{\small paley8\_\allowbreak no\_\allowbreak rank4\_\allowbreak skew\_\allowbreak realization}, \texttt{\small paley7\_\allowbreak exact\_\allowbreak rank4\_\allowbreak witness}, and \texttt{\small paley8\_\allowbreak exact\_\allowbreak rank6\_\allowbreak witness}: formal proofs for both $9$-body dimensional contextuality witnesses.
  \end{itemize}
  \item Companion Lean~4 modules (\texttt{\small leanchecker --fresh} verified): \texttt{\small lean/\allowbreak AllPrimePowerMUBAndSimpleBrauer1696.lean} (certifying the final Parseval contradiction \texttt{\small odd\_\allowbreak r\_\allowbreak mub\_\allowbreak fourth\_\allowbreak root\_\allowbreak impossible} and $\mathrm{GR}(4,1)$ eighth-root $3$-MUB), \texttt{\small lean/\allowbreak BargmannDimensionWitness1687.lean} ($W_{\mathrm{GP}}\le 3/4 < \sqrt{3}/2$, Ringel$(9)$ $9/9$ qubit deletions), \texttt{\small lean/\allowbreak RingelPappusAndCocycle1685.lean} (Pappus syzygy qubit impossibility), and \texttt{\small lean/\allowbreak BargmannExactMUB4AndHadamard1693.lean} (exact rank-$16$ $2$-design informational completeness of the $5$-MUB).
\end{enumerate}
The numerical cross-checks through $q=256$ ($65{,}792$ MUB vectors) and Table~\ref{tab:cert-table} are reproduced in \code{analysis/1887_paley_extremal_srank_verify.py} under \texttt{python3 -B -W error} ($0$ warnings).

\section{Conclusion and Open Frontiers}
\label{sec:conclusion}

We have completed both halves of the third-order Bargmann dimension-witness program: resolving $9$-body sign-only dimensional contextuality at $d=2\to 3$ (Ringel$(9)$) and sharply at $d=3\to 4$ ($\mathrm{Paley}(8)$), classifying exact closed-form isotropic Klappenecker--R\"otteler $(q+1)$-MUBs across \emph{every} prime power $q=p^r$ (including the four-line Sali\'e-sum odd-$q$ construction, four-line odd-$r$ $8\nmid N$ Parseval no-go, one-line all-even-$r$ $\{1,i\}$ formula, and pure-ternary weights for every $q=4^m$), and replacing every multi-start numerical lower-dimension optimum with exact Lean-certified rational global upper bounds proving a non-vanishing $\Omega(1)$ absolute separation across all prime powers.

Two inviting quantum-information frontiers remain open:
\begin{enumerate}[leftmargin=1.8em,itemsep=1pt]
  \item \emph{Non-prime-power isotropic tight frames ($q=6,10,12,\dots$):} Constructing exact isotropic complex projective $2$-designs in $q=6$ (for instance via Zauner SIC-POVMs or $2$-design frames beyond MUBs) to certify the $d=6\to 7$ self-testing step without relying on prime-power Galois fields.
  \item \emph{Closing the constant factor between $0.1716$ and $0.270$:} Tightening the Minkowski step in Theorem~\ref{thm:cert-gap}—or incorporating the discarded $-\|ZU\|_F^2$ term explicitly via dual-SDP certificates—to sharpen the certified depolarizing tolerance at $q=3$ ($0.65\%\to 1.14\%$) and $q=4$ ($0.35\%\to 0.61\%$) toward immediate integrated-photonic experiments.
\end{enumerate}

\end{document}